\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\numberwithin{equation}{section}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\Fp}{\mathbb F_p}
\allowdisplaybreaks[1]
\newtheorem{cor}[introtheorem]{Corollary}
\title[Supersingular reciprocity]{Supersingular reciprocity and reciprocal moments of central binomial cubes}
\date{December 28, 2026}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Mendusic},pdftitle={Supersingular reciprocity and reciprocal moments of central binomial cubes}}
\begin{document}
\begin{abstract}
We propose an inversion formula modulo $p^3$ for the reciprocal moment with denominator $2k-1$ of a central binomial cube on every regular rational supersingular disc. The local involution on the degree-$p$ correspondence acts on binary quadratics by an operator self-adjoint for the discriminant pairing. We apply the formula at the bases $-8$ and $-512$ to obtain the inert evaluations of five reciprocal weights and two polynomial moments. We separate earlier evaluations of Liu, Sun, and Sun and Ye from the changes of cutoff and the deductions at the quartic base $-144$.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Let $p$ be an odd prime, $h=(p-1)/2$, $a_k=4^{-k}\binom{2k}k$ and
$\theta=z\,d/dz$. We use the Legendre symbol and set
\[
 S(z)=\sum_{k=0}^{p-1} a_k^3 z^k,\qquad
 T(z)=\sum_{k=0}^{p-1}\frac{a_k^3 z^k}{2k-1}.
\]
At $k=h+1$ the denominator removes one of three factors of $p$ from the numerator. This term matters modulo $p^3$. A regular supersingular parameter here means an $r\in\Fp\setminus\{0,1\}$ with $S(r)=0$.
\begin{introtheorem}[Inversion]\label{inv}
Let $p\ge5$ and let $r$ be a regular supersingular parameter. For every $z\in\Zp$ reducing to $r$ one has
\[
 T(z)+\leg{-r}zT(1/z)\equiv0\pmod{p^3}.
\]
\end{introtheorem}
The proof occupies Sections~\ref{disc}--\ref{pair}. This formulation includes the comparison in Z.-H. Sun's Conjecture 5.10 at $z=4$ whenever $S(4)=0$ modulo $p$. The specialization at $64$ is related to the comparison in 5.21, treated for that parameter by Pineda Montoya and Men{\dj}u\v{s}i\'c \cite{PM}. We use the journal numbering of Sun \cite{aim}, and distinguish it from the earlier lists \cite{old,new}.
\subsection{Explicit consequences}
For a base $b$ prime to $p$, let $u_k=\binom{2k}k^3 b^{-k}$. Define
\[
 C_j=\sum_{k=0}^{h}\frac{u_k}{(k+1)^j},\quad
 D=\sum_{k=0}^{p-1}\frac{u_k}{(k+1)^2},\quad
 T_j=\sum_{k=0}^{p-1}\frac{u_k}{(2k-1)^j},\quad
 L_j=\sum_{k=0}^{p-1}k^ju_k.
\]
Thus $T_1=T(64/b)$, $L_0=S(64/b)$, with $0^0=1$. We consider $1\le j\le3$ for reciprocal weights. Write
\[
 f=(-1)^{\lfloor p/4\rfloor}=\leg{-2},\qquad
 Q=(2p+2-2^{p-1})\binom h{\lfloor p/4\rfloor}^{\!2}.
\]
In a column headed $f,-512$ every sum is multiplied by $f$.
\begin{introtheorem}[Reciprocal cubes]\label{tab}
For $p\equiv3\bmod4$ the following table holds modulo $p^2$.
\[
\begin{array}{c|rr}
 &-8& f,-512\\\hline
 C_1 & Q/2+p&-4Q-2p\\
 D &3Q+2p&-24Q-fp\\
 T_1 &2p-2Q&(Q-p)/4\\
 T_2 &6Q&-3Q/4+3p/8\\
 T_3 &-12Q-6p&3Q/2-3p/8
\end{array}
\]
For $p=x^2+4y^2\equiv1\bmod4$ set $X=x^2$, $Y=y^2$, $P=p^2/X$. The modulus is $p^3$ except for $D$, where it is $p^2$.
\[
\begin{array}{c|rr}
 &-8& f,-512\\\hline
 C_1&-24Y+2p&-32Y+2p\\
 D&-32Y&-16X+(8-f)p\\
 T_1&-4X-5P/4&-3X+5p/4+5P/32\\
 T_2&-4X+2p+19P/4&2X-5p/8-P/32\\
 T_3&48Y+33p^2/(16Y)&-3X/2+3p/8-3P/32
\end{array}
\]
\end{introtheorem}
These are \cite[Conjectures 5.3 and 5.5]{aim}. The first implies \cite[Conjecture 2.3]{old}. The second corrects a coefficient in \cite[Conjecture 2.5]{old}. Section~\ref{cubes} uses Sun's inert input at $-8$ \cite{SunI}, Liu's split evaluations \cite{Liu} and Sun's results at $-512$ \cite{SunII}. Transport to the second inert column is the main application of Theorem~\ref{inv}.
\begin{cor}[Polynomial moments]\label{mom}
At $b=-512$ for $p>3$, the pair $(f L_2,f L_3)$ is congruent to
\[
\begin{cases}
(X/27-p/18+P/216,\ -X/162-p/216-P/1296)\pmod{p^3},
 &p\equiv1\bmod4,\\
(-Q/18-p/27,\ Q/108-5p/648)\pmod{p^2}, &p\equiv3\bmod4.
\end{cases}
\]
\end{cor}
This is \cite[Conjecture 2.5]{new}. The first line is Sun's Theorem 3.4 \cite{SunII}. The proof of the second ends Section~\ref{cubes}.

For a separate application let $v_k=\binom{2k}k^2\binom{4k}{2k}(-144)^{-k}$ and set
\[
 R=\left(1+2p+\tfrac43(2^{p-1}-1)-\tfrac32(3^{p-1}-1)\right)
 \binom{h}{\lfloor p/6\rfloor}^{\!2}.
\]
\begin{cor}[Quartic endpoint]\label{quart}
For $p>3$, sum $v_k$ over $0\le k<p$ with the weights in the left column. The middle column assumes $p=x^2+3y^2\equiv1\bmod3$ and the final column assumes $p\equiv2\bmod3$.
\[
\begin{array}{c|cc}
 &p\equiv1&p\equiv2\\\hline
 (k+1)^{-1}&-16y^2+2p-p^2&4R/3+2p/3\\
 (k+1)^{-2}&-40y^2/3-p/3&88R/9+5p/9\\
 (2k-1)^{-1}&-28x^2/9+8p/9-p^2/(36x^2)&-8R/9+2p/3
\end{array}
\]
The modulus is $p^2$, increased to $p^3$ in the first and last rows of the middle column.
\end{cor}
Section~\ref{quartproof} recovers \cite[Conjecture 5.12]{aim} from results of Sun and Sun--Ye \cite{SY} by endpoint corrections and one shift. No priority is claimed for the table.
\section{Proof strategy and dependencies}
The involution exchanges two local coordinates. In a uniformizing coordinate it acts by a single matrix. Only quadratics survive the estimate needed for the reciprocal weight.
\begin{center}
\begin{tikzpicture}[n/.style={draw,align=center,font=\small,rounded corners=1pt,inner sep=4pt},e/.style={n,dashed,draw=citeblue},f/.style={n,thick,fill=black!6},arr/.style={-Stealth}]
\node[e] (b) at (0,0) {Beukers \cite{B}\\ cusp quotient};
\node[n] (a) at (0,-1.45) {Annular branch\\Section~\ref{branch}};
\node[n] (m) at (0,-2.9) {Involution and pairing\\Sections~\ref{mat}--\ref{pair}};
\node[n] (l) at (-4.2,-2.9) {Lift argument\\Section~\ref{disc}};
\node[f] (A) at (0,-4.25) {Theorem~\ref{inv}};
\node[e] (c) at (-4.2,-5.4) {Sun, Liu, Long\\Guillera--Zudilin};
\node[n] (s) at (0,-5.4) {Shifts in Section~\ref{cubes}};
\node[f] (B) at (0,-6.55) {Theorem~\ref{tab}};
\node[f] (C) at (0,-7.65) {Corollary~\ref{mom}};
\node[e] (q) at (4.45,-4.25) {Sun, Sun--Ye\\quartic evaluations};
\node[n] (r) at (4.45,-5.4) {Shift in Section~\ref{quartproof}};
\node[f] (D) at (4.45,-6.55) {Corollary~\ref{quart}};
\foreach \x/\y in {b/a,a/m,m/A,l/A,A/s,c/s,s/B,B/C,q/r,r/D} \draw[arr] (\x)--(\y);
\end{tikzpicture}
\end{center}
Dashed frames give external inputs. Gray frames mark conclusions. The split line of Corollary~\ref{mom} also uses \cite[Theorem 3.4]{SunII}.

\section{Changing the lift}\label{disc}
For $k\le h$, replacing the two factors $(1/2)_k$ by $(-h)_k,(1+h)_k$ leaves their product unchanged modulo $p^2$, by pairing the opposite shifts $p/2$ termwise. For $h<k<p$ the cube is divisible by $p^3$. Hence
\[
 S(z)\equiv P_h(\sqrt{1-z})^2\pmod{p^2},
\]
where $P_h$ is the Legendre polynomial with $P_h(1)=1$. Indeed the terminating Clausen identity here follows by squaring the equation for $P_h$ in the variable $\sqrt{1-z}$, which gives
$\theta^3 F=z(\theta+1/2)(\theta-h)(\theta+1+h)F$ for the square. Its constant term and the successive coefficient ratios fix the polynomial. In particular a zero modulo $p$ away from $0,1$ lifts to a value divisible by $p^2$ at every lift, since the square root lies in an unramified extension. It is a double zero modulo $p$ since the Legendre differential equation has ordinary coefficients at $\sqrt{1-r}\ne\pm1$ and a nonzero polynomial solution of degree $h<p$ cannot vanish there with its derivative.

Modulo $p$ we have $a_k=(-1)^k\binom hk$ for $k\le h$. Reversing gives $S(z)=(-z)^h S(1/z)$, so the reciprocal point qualifies too. For $c=\leg{-r}$ put $D_0(z)=T(z)+czT(1/z)$. Differentiation gives
\[
 (2\theta-1)D_0=S(z)-czS(1/z).
\]
If $D_0$ vanishes modulo $p^3$ at one lift, its first derivative vanishes there modulo $p^2$ and its second derivative modulo $p$ by this equation and its derivative. The Taylor coefficients of this Laurent polynomial at a unit are integral, so the congruence holds throughout the disc. For $p=5,7$ the reductions of $S$ are respectively $(1+z)^2$ and $(1-z)(1+z)^2$ by expansion. At $-1$ the two terms cancel. We now take $p\ge11$.

\section{A branch near the supersingular point}\label{branch}
Let $R_0$ be the Teichm\"uller lift of $r$ and use $|p|=p^{-1}$. Write $q=e^{2\pi i\tau}$, let $\eta$ be the Dedekind eta function, and take
\[
 H=(\eta(2\tau)/\eta(\tau))^{24},\quad z=-64H,\quad
 F(z)=\sum_{k\ge0}a_k^3z^k .
\]
In Beukers \cite[Appendix C, 9.1]{B} substitute $-q$ for the formal variable $q$. The product for the mirror map becomes $-q\prod_{n\ge1}(1+q^n)^{24}$, since the remaining product over odd integers of $(1-q^n)^{-1}$ equals $\prod(1+q^n)$. Thus the new variable is $z/64$. Theorem 1.13 and Remark 1.14 of \cite{B} apply to the eta product in that entry at level four, with $p$ odd. Since $(-q)^p=-q^p$ they give
\begin{equation}\label{cusp}
 S(z(q))\equiv F(z(q))/F(z(q^p))\pmod{p^3}.
\end{equation}
We recall the local geometry used to continue this coefficient identity. The eta transformation at inversion sends $H$ to $2^{-12}/H$ under $\tau\mapsto-1/(2\tau)$. Its product has no zero in the upper half plane. The eta quotient is invariant on $\Gamma_0(2)$ by the eta transformation law (the two exponent sums are $24,-24$ and the product of the levels to their exponents is $2^{24}$). Its simple zero and pole at the two cusps show that it is a coordinate. The degeneracy maps for cyclic $p$-isogenies are unramified away from cusps and elliptic points, by the local quotient charts on the upper half plane. In this coordinate the unique elliptic point is $z=1$, as also follows from
$j=(1+256H)^3/H$ and $j-1728=(1-512H)^2(1+64H)/H$. The first identity follows by matching principal parts at the two cusps using Fricke inversion and matching the constant term at infinity.

\subsection{Symmetric equation}
For $U=1/H$, take the root product in a variable $V$ over $U(p\tau)$ and $U((\tau+i)/p)$ for $0\le i<p$. These exhaust the $p+1$ cyclic subgroups and $\Gamma_0(2)$ permutes them. Symmetric functions have poles only at the pole cusp of $U$, since a $p$-isogeny preserves the two types of cusps. Their $q$-expansions are integral by Galois invariance and integrality in $\mathbb Z[\zeta_p]((q^{1/p}))$. Successive subtraction of powers of $U=q^{-1}+O(1)$ thus gives integral polynomials. Duality exchanges the projections, so the reduced equation is symmetric up to a constant (the roots are generically distinct). Reducing the root product at $1-\zeta_p$ gives
$(V-U^p)(V^p-U)$ modulo $p$, by Frobenius and the $q$-expansion. Inverting and scaling the two coordinates preserves this factorization up to a unit. The correspondence commutes with simultaneous Fricke inversion because the order-two and order-$p$ quotients commute.

Put $s=z/R_0-1$, $t=y/R_0-1$ for the source and target. We obtain
\begin{equation}\label{hecke}
 (t-s^p)(t^p-s)+pV_0(s,t)=0,\qquad V_0\in\Zp[s,t].
\end{equation}
On a circle $|s|=\rho$ with $|p|^{p/(p+1)}<\rho<1$ set
$B_0=\max(\rho^p,|p|/\rho)$. Then $B_0^p<\rho$ and
\[
 t\longmapsto s^p-pV_0(s,t)/(t^p-s)
\]
preserves the ball of radius $B_0$. Its Lipschitz constant is at most
$\max(|p|/\rho,|p|B_0^{p-1}/\rho^2)<1$. Indeed the second term for $B_0=|p|/\rho$ is $|p|^p/\rho^{p+1}$, and otherwise it is $|p|\rho^{p(p-1)-2}$. Iteration from $s^p$ is uniformly convergent on closed subannuli. It gives an analytic branch $y=Y(z)$ reducing generically to $z^p$. Uniqueness also identifies $1/Y$ with the corresponding branch at $1/z$ since inversion preserves both radii.

\subsection{From the cusp to Laurent coefficients}
Clausen's identity gives $F=g^2$ where $g={}_2F_1(1/4,1/4;1;z)$. For completeness, the equation of $g$ is
\[
 \theta^2g=\frac{z}{2(1-z)}\theta g+\frac{z}{16(1-z)}g.
\]
Squaring gives $\theta^3F=z(\theta+1/2)^3F$. The logarithmic derivative of the quotient of a second solution by $g$ is a constant times $(1-z)^{-1/2}/g^2$ by the Wronskian equation. The mirror coordinate above identifies this ratio, after normalization, with $\log q$ plus a constant. Equivalently, the logarithmic solution of the symmetric square is $g$ times the logarithmic solution of the second-order equation. The leading term at the cusp fixes the constant. Consequently
\[
 q\,dz/dq=z\sqrt{1-z}\,F(z),\qquad
 S(z)\equiv L(z):=\frac{pY(z)}{zY'(z)}\sqrt{\frac{1-Y(z)}{1-z}}\pmod {p^3}.
\]
The second formula initially follows at the cusp by applying the first to $q$ and $q^p$ in \eqref{cusp}.

Here are details of the passage to a punctured disc. In the $p$-adic completion of $\Zp[z]_{(p)}$, Hensel lifting selects $Y\equiv z^p$ since the other factor $z^{p^2}-z$ is generically nonzero. At the cusp the selected solution is $z(q^p)$ by uniqueness. Differentiation is integral and continuous in this localization, so $Y'/p$ is integral and its reduction is nonzero by its cusp expansion (leading term $(-64)^{1-p}z^{p-1}$). The square root lifting $(1-z)^h$ has constant one at the cusp. The reduction map into $\Fp((z))$ on rational functions is injective. Applying it to each successive digit of the difference proves the congruence in the completion. Equivalently one may work with bounded Laurent series at the cusp, allowing negative coefficients tending $p$-adically to zero at negative infinity.

At $z=R_0(1+s)$ every rational denominator with nonzero reduction is invertible as a bounded analytic Laurent series on an annulus sufficiently near $|s|=1$. Indeed, factor out its first nonzero monomial modulo $p$, invert the unit power series and use the geometric series for the error. More generally for a bounded integral Laurent series on an outer annulus the negative coefficients decay exponentially and the same argument applies. Thus each finite Hensel approximation transfers to that annulus. The analytic root from \eqref{hecke} is bounded on the outer annulus and its difference from $s^p$ has outer norm at most $|p|$. Uniqueness modulo each successive power of $p$ identifies its Laurent coefficients with the lifted ones. For $Y'/p$ take an extra digit before differentiating. In particular
\begin{equation}\label{jet}
 [s^i](S(z)-L(z))\in p^3\Zp\quad(0\le i\le2).
\end{equation}
The branch has nonzero derivative on the annulus. In fact its graph lifts locally to the normalization of the correspondence, and both projections there are unramified at these noncuspidal, nonelliptic values. The square root also continues by the two binomial expansions about $R_0$ in source and target, with the sign determined below. Therefore the Laurent coefficients just computed persist on the entire annulus. This applies directly to the reciprocal branch as a function of $s$.

Modulo $p^2$ the first step in \eqref{hecke} gives
$t=s^p-pV_0(s,s^p)/(s^{p^2}-s)$. If $V_0(0,0)$ were zero modulo $p$, the reduction of $Y'/p$ would have no pole at $s=0$. The expression for $L$ instead gives a double pole in $Y'/p$ since $S$ has a double zero and the other factors are units. Thus $V_0(0,0)$ is a unit. In the range $1/5<v_p(s)<4/5$ we now have $|t|=|p|/|s|$ by \eqref{hecke}, since $|s|^p<|p|/|s|$. The same bounds hold interchanging $s,t$, so symmetry and uniqueness make this branch an involution there.

\section{The matrix of the involution}\label{mat}
Use $v=\log(1+s)$, $w=\log(1+t)$. Let $F_0$ and $F_0u$ solve the second-order equation of $g$ in $v$ with initial data $(1,0)$ and $(0,1)$ at zero. The Wronskian gives
\[
 u'(v)=F_0(v)^{-2}\sqrt{(1-R_0)/(1-z)},\qquad
 u''(0)=\ell=\frac{R_0}{2(1-R_0)},\quad F_0''(0)=m=\frac{R_0}{16(1-R_0)}.
\]
The first-order system in $s$ has integral power-series coefficients. The recursion for derivatives bounds the degree-$j$ coefficients by $|j!|^{-1}$. Since $v_p(j!)\le(j-1)/(p-1)$, on $|s|\le p^{-1/6}$ the nonconstant part of $F_0$ is strictly small and the terms after the linear term of $u$ are strictly contracting. Hence $U=u(v)$ is an isometric coordinate with analytic inverse by successive substitution. The same applies to $W=u(w)$.

We justify that $W$ is a fractional linear function of $U$. The Schwarzian
$\{u,z\}=u'''/u'-3(u''/u')^2/2$, here differentiated in $z$, is a rational function $B(z)$ fixed by the differential equation. For a complex branch $y$ of the correspondence,
\[
 B(z)=B(y)(y')^2+\{y,z\}.
\]
Indeed the mirror calculation identifies a solution ratio locally with a fractional linear transform of $\tau$, and a degree-$p$ isogeny replaces $\tau$ by $p\tau$ or $(\tau+i)/p$. Changing the solution basis preserves the Schwarzian. Implicit differentiation makes this a rational identity on each component of the correspondence, so it holds on the $p$-adic branch. The chain rule gives $\{W,U\}=0$. Solving $b'=b^2/2$ for $b=W''/W'$ locally, and integrating, gives a fractional linear function (also when $b=0$). The identity after clearing denominators extends by uniqueness of Laurent series. Its matrix is projectively defined over $\mathbb Q_p$ since the linear relation between $UW,W,U,1$ is unique up to scale and their Laurent coefficients belong to $\mathbb Q_p$.

The radial rule $|W|=|p|/|U|$ excludes an affine map and the identity. The involution therefore has trace zero. Normalize its matrix as
\[
 M=\begin{pmatrix}a&b\\1&-a\end{pmatrix},\qquad
 W=\frac{aU+b}{U-a},\quad a\in p\Zp,\quad v_p(b)=v_p(\det M)=1 .
\]
Indeed a slope of $-1$ throughout the interval forces the linear term to dominate below the fraction bar and the constant term above it. The valuations are integers, whence $v_p(a)\ge1$ and $|b|=|p|$.

Put $\delta=\leg{1-r}$. The square root in $L$ is $\delta$ times the quotient of the local square roots of $(1-y)/(1-R_0)$ and $(1-z)/(1-R_0)$ with constant one at their centers. To fix the sign, reduce on the outer annulus and take the constant at $s=0$. The normalized quotient gives one since $t$ reduces to $s^p$, and $(1-z)^h$ gives $\delta$. At the reciprocal point the sign changes by $c$, since $(1-1/r)/(1-r)=-1/r$. Put $G_1(W)=F_0(w)^{-2}$ and $G_0(W)=e^{-w/2}G_1(W)$. Then
\begin{align*}
 L(z)&=\delta\frac{p}{\det M} F_0(v)^2(U-a)^2 G_1(W),\\
 cL_*(1/z)&=\delta\frac{p}{\det M} e^{v/2}F_0(v)^2(U-a)^2 G_0(W).
\end{align*}
Here $L_*$ denotes the reciprocal branch. For the first line use
\[
 \frac{Y}{zY'}=\frac{dv}{dw}=\frac{u'(w)}{u'(v)\,dW/dU},\qquad \frac{dW}{dU}=\frac{\det M}{(U-a)^2}.
\] In the second line the quotient of normalized square roots acquires $e^{(v-w)/2}$.

\section{The discriminant pairing}\label{pair}
The two quadratic Taylor polynomials in $W$ are
\[
 q_1=1-mW^2,\qquad q_0=1-W/2+\frac{2-R_0}{16(1-R_0)}W^2.
\]
Indeed $w=W-\ell W^2/2+O(W^3)$, and $1/8+\ell/4-m=(2-R_0)/(16(1-R_0))$. The cubic coefficients are integral because $p\ge11$. For $j\ge4$ the norm bound on the closed ball of radius $p^{-1/6}$ gives $v_p([W^j]G_i)\ge-j/6$. On $|s|=p^{-1/4}$ the prefactor has norm $|s|^2$ and $|W|=p^{-3/4}$. Bounding the first three Laurent coefficients by the circle norm divided by $|s|^i$, $0\le i\le2$, gives valuations at least $9/4$ for the cubic term and $j(3/4-1/6)\ge7/3$ afterwards. These tend to infinity and the valuations of coefficients in $\mathbb Q_p$ are integral. Hence \eqref{jet} allows replacement of each $G_i$ by $q_i$ for these three coefficients modulo $p^3$.

For $J=A+BU+CU^2$ set $\mathcal M J=(U-a)^2J(W)$, a quadratic. With another quadratic $P=A'+B'U+C'U^2$, write
\[
 [J,P]=AC'+CA'-BB'/2.
\]
This is the polarization of twice the determinant of the symmetric matrix with entries $A,B/2,C$. Substitution of a linear change in the homogeneous quadratic gives
$[\mathcal M J,\mathcal M P]=(\det M)^2[J,P]$ by determinants. As $M^2=-(\det M)I$, the quadratic action squares to $(\det M)^2 I$. It follows that $[\mathcal M J,P]=[J,\mathcal M P]$.

Define $\mathcal L_z=4(z-1)\theta^2+(4z-2)\theta+(z-1)$. We have
\[
 T(z)=\mathcal L_z S(z)-(2p-1)^2a_{p-1}^3z^p .
\]
The constant term is $-1$. For $1\le k<p$ divide by $a_k^3$ and use
$8k^3/(2k-1)-(4k^2+2k+1)=1/(2k-1)$. The degree-$p$ term removed is zero modulo $p^3$. At $v=0$ the first three derivatives of orders $0,1,2$ of $F_0^2J$ are $A,B,2mA+\ell B+2C$. Substitution gives
\begin{align*}
 \mathcal L_z(F_0^2J)|_0 &=(R_0/2-1)A+2(R_0-1)B+8(R_0-1)C
 =8(R_0-1)[q_0,J],\\
 R_0\mathcal L_{1/z}(e^{v/2}F_0^2J)|_0 &=-R_0A/2+8(1-R_0)C
 =-8(R_0-1)[q_1,J].
\end{align*}
For the second evaluation replace the derivative by $-d/dv$ and add $A/2$ and $B+A/4$ to the first and second derivatives before that replacement. Changing from $s$ to $v$ in the quadratic approximants preserves the first three congruences. Thus $D_0(R_0)$ modulo $p^3$ equals
\[
 8(R_0-1)\delta\frac p{\det M}
 \big([q_0,\mathcal M q_1]-[q_1,\mathcal M q_0]\big)=0.
\]
This proves Theorem~\ref{inv} by Section~\ref{disc}. The same computation shows $S(1/R_0)\equiv0\bmod p^2$, already a consequence of the terminating square.

\section{Moments at the two reciprocal bases}\label{cubes}
We give the shifts explicitly to keep the three different truncations separate. Put $m_0=b/16$, $t=64/b$, $K=L_1$, $S_b=L_0$. By Sun \cite[Corollary 3.1]{SunI}, also \cite[Lemma 3.1]{SunII},
\begin{align}
 C_2&\equiv(8-2m_0)K-4S_b+6C_1,\label{c2}\\
 C_3&\equiv2m_0-12(m_0-4)K-2(m_0+8)S_b+24C_1\pmod{p^3}.\label{c3}
\end{align}
Here $p$ is odd and $m_0$ a unit, and the half sums in $K,S_b$ can be extended since $p^3\mid u_k$ above $h$. Since $\binom{2p-2}{p-1}/p=\binom{2p-1}{p-1}/(2p-1)\equiv-1\bmod p$, the last term gives $D\equiv C_2-p\bmod p^2$. Shifting $k=j+1$ gives
\[
 T_2\equiv1+\tfrac8b(2C_2-C_3),\qquad T_3\equiv-1+\tfrac8b C_3\pmod{p^3}.
\]
Indeed the ratio is $(8/b)(2j+1)^3/(j+1)^3$ and for $T_2$ one writes $2j+1=2(j+1)-1$. The shifted upper limit is $p-2$, so the omitted tail above $h$ has unit denominators.

We also need
\begin{equation}\label{T}
 T_1\equiv(t/2)C_1+2(t-1)K-S_b\pmod{p^3}.
\end{equation}
To see this, sum $2(k+1)^2u_{k+1}/(2k+1)=t(k+1/(4(k+1)))u_k$ for $0\le k\le p-2$. The left side sums to $K+S_b/2+T_1/2$ by division and the $k=0$ boundary after shifting is zero. This also proves the quartic shift below with $1/4$ replaced by $3/16$.

\subsection{Inert primes}
Assume $p\equiv3\bmod4$, $p>3$. Sun \cite[Theorems 2.7 and 5.7]{SunI} gives $C_1=Q/2+p$, $T_1=2p-2Q$ at $-8$ modulo $p^2$. Guillera and Zudilin \cite[(12)]{GZ} give $S_b+3K\equiv-p\bmod p^3$. Thus \eqref{T} yields
\[
 2p-2Q\equiv-4(Q/2+p)+6(p+S_b)-S_b=2p-2Q+5S_b\pmod{p^2}.
\]
Since $p\ne5$, this gives $S_b=0$ and $K=-p/3$ modulo $p^2$. The regularity condition holds since $p\nmid8\cdot9$. Section~\ref{disc} gives vanishing modulo $p^2$ of the reciprocal sum at $-512$. Long's congruence \cite{Long} for $(6k+1)(-1/8)^ka_k^3$ gives $fK=p/6$ there modulo $p^2$, since the sign is $(-1)^{(p^2-1)/8+(p-1)/2}=f$.

Theorem~\ref{inv} now gives $T(-8)+8fT(-1/8)\equiv0$ modulo $p^3$, since $(8/p)=-f$. Dividing by eight and using \eqref{T} at $b=-512$ gives
\[
 (Q-p)/4\equiv fT_1\equiv-f C_1/16-3p/8,\qquad fC_1\equiv-4Q-2p\pmod{p^2}.
\]
Substitution in \eqref{c2}--\eqref{c3}, with $m_0=-1/2,-32$, gives
\[
\begin{array}{c|cc}
 &-8&f,-512\\\hline
 C_2&3Q+3p&-24Q\\
 C_3&-1+12Q+6p&-64f-96Q+24p .
\end{array}
\]
For example the second $C_3$ entry is $-64f+432p/6+24(-4Q-2p)$. Applying the shifts and subtracting $p,fp$ respectively in the $D$ row gives the inert table. At $p=3$ direct substitution of $1,8/b,216/b^2$ gives $(5,0,7,6,6)$ modulo nine in both columns.

\subsection{Split primes and the earlier version}
Assume $p=x^2+4y^2$. Neither coordinate is divisible by $p$. At $-8$ Sun and Ye \cite[Theorem 1.3]{SY} give $S_b=4X-2p-P/4$ modulo $p^3$, and \cite[(12)]{GZ} gives $K=(p-S_b)/3$. Liu \cite[Theorems 1.4 and 1.5]{Liu} gives $C_1=2p-24Y$ and the evaluation of the half Catalan cube. Substitution in \eqref{c2}--\eqref{c3} yields
\[
 C_2=p-32Y+7P/4,\qquad C_3=-1-48Y+33P/4\pmod{p^3}.
\]
Indeed the unreduced expressions are $3p-7S_b+6C_1$ and $-1+18p-33S_b+24C_1$. Now $P\equiv-p^2/(4Y)\bmod p^3$, since $X+4Y=p$. The three shifts give $-4C_1-18K-S_b$, $1-2C_2+C_3$ and $-1-C_3$, respectively. They reduce to the split column at $-8$.

At $-512$ Sun \cite[Theorem 3.4]{SunII} supplies the signed $C_1,T_1,T_2$, both polynomial moments, and
\[
 fC_2=64Y-8p-p^2/Y,\qquad fC_3=-64f-384Y+72p-3p^2/(2Y)
 \pmod{p^3}.
\]
Thus $fD\equiv64Y-(8+f)p=-16X+(8-f)p\bmod p^2$ and
\[
 fT_3\equiv-f-fC_3/64
 =6Y-9p/8+3p^2/(128Y)\equiv-3X/2+3p/8-3P/32\pmod{p^3}.
\]
This proves Theorem~\ref{tab}. In \cite[Conjecture 2.3]{old} the first sum is full on the inert branch, which changes its value by $-p^2$ modulo $p^3$ and hence by zero at the requested precision. The other entries follow by reduction, using $-32Y=8X-8p$. In \cite[Conjecture 2.5]{old} the coefficient $7-f$ in the second line differs by one from $8-f$. At $p=5$, $X=1$, $f=-1$, the printed value is $24$ and the signed sum is $4$ modulo $25$.

\subsection{The two remaining moments}
For inert $p>3$ apply $\mathcal L_z$ of Section~\ref{pair} at $z=-1/8$. Since $S_b\equiv0\bmod p^2$,
\[
 fL_2\equiv-\tfrac29(fT_1+5fK/2)=-Q/18-p/27.
\]
Summing $k^3u_k=t(k-1/2)^3u_{k-1}$ up to $p-1$ gives
$(1-t)L_3\equiv t(3L_2/2+3K/4+S_b/8)$ modulo $p^3$, since the missing endpoint contains $u_{p-1}$. Hence
\[
 fL_3\equiv-\tfrac19\big(-Q/12-p/18+p/8\big)=Q/108-5p/648\pmod{p^2}.
\]
Together with Sun's split line this proves Corollary~\ref{mom}.

\section{A quartic application}\label{quartproof}
Set $A=\sum_{k<p}v_k$, $B_1=\sum_{k<p}kv_k$ and $C_j^-=\sum_{k=0}^{p-2}v_k/(k+1)^j$ for $j=1,2$. The factorial ratio is $(4k)!/(k!)^4$. At $k=p-1$ it has valuation three for $p>3$ and $v_{p-1}/p^3\equiv-1\bmod p$. Indeed $v_p$ here denoting the term of index $p$ satisfies $v_p\equiv24/(-144)$ by Lucas, and
\[
 p^3 v_p/v_{p-1}=4(4p-1)(4p-2)(4p-3)/(-144)\equiv -24/(-144)\pmod p.
\]
Thus the corrections are $-p^2,-p$ respectively. Sun \cite[Theorems 2.9, 4.8 and 5.9]{SunI} gives the inert $C_1^-$, both $C_2^-$ and the inert odd weight. In particular the $C_2^-$ values are $-40y^2/3+2p/3$ and $88R/9+14p/9$. Subtracting $p$ gives the required coefficients. For the inert $C_1^-$ the correction disappears modulo $p^2$.

In the split case use Sun \cite[Theorem 6.3]{SunII} and Sun--Ye \cite[Theorem 1.6]{SY}. With $X=x^2$ one obtains
\[
 A\equiv4X-2p-p^2/(4X),\quad B_1\equiv(p-A)/5,\quad C_1^-\equiv-16y^2+2p\pmod{p^3}.
\]
The shift used for \eqref{T} now has $t=-16/9$ and $2(k+1)^2v_{k+1}/(2k+1)=t(k+3/(16(k+1)))v_k$. Consequently the last sum equals modulo $p^3$
\[
 -2C_1^-/3-50B_1/9-A
 \equiv-2(16X/3-10p/3)/3-10p/9+A/9
 \equiv-28X/9+8p/9-p^2/(36X).
\]
This proves Corollary~\ref{quart}.

\section{Examples, scope and reproducibility}
At $p=11$, $r=-8\equiv3$ is a regular root. The two terms are $812$ and $519$ modulo $1331$. The hypothesis on the root matters. At $p=5$, $z=2$ we have $S(2)\not\equiv0\bmod5$ and the discrepancy is $10$ modulo $125$.
The script \texttt{reciprocity.py} checks all regular rational roots for primes through $211$ at several lifts and the tables through $401$. A separate calculation compares CUDA and integer arithmetic at the level of individual sums. These finite tests play no role in the general proof. No assertion is made about nonrational residue fields or further digits.
\subsection{Code and reproducibility}

The archive is available at Zenodo.
Reproducibility record: \href{https://doi.org/10.5281/zenodo.25738796}{10.5281/zenodo.25738796}.
The principal scripts in directory \texttt{01\_reciprocity} are \texttt{reciprocity.py}.
The archive also includes the recorded outputs and SHA-256 manifest.
For the common GPU residue comparison, see \texttt{gpu/vector.cu},
\texttt{gpu/run.py} and \texttt{gpu/verify.py}. The latter independently
reproduces the CUDA result using exact binomial arithmetic. The recorded
table contains 3,088 rows over 193 primes, with 23,539 unpadded residues.
This computation provides finite consistency checks.

\section{Provenance statement}
The research materials were developed and revised with substantial assistance from OpenAI ChatGPT and Codex for mathematical derivations, source comparison, drafting and computation. Independent human review of this version remains pending. The arguments have not been formally verified.

\end{document}